\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Gfour}{\mathcal{G}_4}
\newcommand{\Gthree}{\mathcal{G}_3}
\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\rot}{\operatorname{rot}}
\newcommand{\Vint}{V_{\mathrm{int}}}
\newcommand{\Lout}{L_{\mathrm{out}}}
\newcommand{\Lin}{L_{\mathrm{in}}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{All-Genera Cycle-to-Topology Bounds, Parity Obstructions,\\
and Extremal Families for Grid-Polygon Billiards}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish a unified all-genera combinatorial theory for midpoint-to-midpoint grid-polygon billiards on both the square lattice $\Gfour$ ($45^\circ$ reflections) and the equilateral triangular lattice $\Gthree$ ($60^\circ$ reflections), valid for arbitrary finite edge-connected cell regions $P$ with any number of holes $h \ge 0$ (manifold or non-manifold). All results flow from a single algebraic-geometric engine, the \emph{Single-Pane Gluing--Transposition Principle} (Lemma~\ref{lem:gluing}): gluing two opposite-side boundary panes across an internal grid segment contracts a transposition of the billiard permutation $\pi_P$ without creating interior closed loops, changing the cycle count $c(P)$ by exactly $\pm 1$. From this principle we prove four theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Parity, Winding, and Ergodicity Obstructions (Theorem~\ref{thm:parity}):} Every finite region $P$ of $A$ cells, $I$ internal panes, and perimeter $L$ satisfies $c(P) \equiv A + I \pmod{2}$, giving $c(P) \equiv A + L/2 \pmod{2}$ in $\Gfour$ and $c(P) \equiv (A - L)/2 \pmod{2}$ in $\Gthree$. In $\Gfour$, every cycle $\gamma$ has even length $|\gamma| \ge 4$ with turning number $4\rot(\gamma) = b(\gamma) - w(\gamma)$, every $4$-cycle is monochromatic, and $\sum_\gamma \rot(\gamma) = A_B - A_W$; in $\Gthree$, every cycle has length $|\gamma| \ge 3$. Consequently, an ergodic billiard ($c(P) = 1$) requires $A + L/2$ odd in $\Gfour$ and $A - L \equiv 2 \pmod{4}$ in $\Gthree$.
    \item \emph{Sharp Dual-Betti Topological Upper Bound (Theorem~\ref{thm:dual-betti}):} For every connected region $P$ in $\Gfour$ or $\Gthree$ with $\Vint$ interior grid vertices, $h$ holes, and boundary pinch multiplicity $p$,
    \[
        c(P) \;\le\; I - A + 2 \;=\; 1 + \Vint(P) + h(P) - p(P),
    \]
    which specializes to $c(P) \le A - L/2 + 2$ in $\Gfour$ and $c(P) \le (A - L)/2 + 2$ in $\Gthree$, and is sharp at every genus $h \ge 0$.
    \item \emph{Universal All-Genera Area and Perimeter Bounds (Theorem~\ref{thm:all-genera}):} For every connected region $P$ of arbitrary genus $h \ge 0$,
    \begin{align*}
        L(P) &\ge 4c(P) \quad\text{and}\quad A(P) \ge 3c(P) - 2 && (\text{in }\Gfour), \\
        L(P) &\ge 3c(P) \quad\text{and}\quad A(P) \ge 5c(P) - 4 && (\text{in }\Gthree).
    \end{align*}
    This proves and extends Defant and Jiradilok's $h = 0$ square-grid remark to all genera $h \ge 0$ (revealing that holes cannot beat the simply connected bounds in $\Gfour$), while establishing a sharp all-genera triangular-grid bound achieved both at $h = 0$ and at $h = 1$ by the \emph{Ring of $6$ Unit Hexagons} ($A = 36$, $L = 24$, $c = 8$).
    \item \emph{Partial Resolution and All-Genera Sharpness for Zhu's Conjectures (Theorem~\ref{thm:zhu}):} We prove Zhu's Conjecture~4.4 ($c \le \frac{1}{6}A + h + 1$) for all $1$-pane-reducible triangular-grid regions and Zhu's Conjecture~4.3 ($c \le \frac{1}{4}(\Lout + 2\Lin + 2)$) for all outer-$1$-pane-reducible regions with hole perimeters $\ge 6$, of arbitrary genus $h \ge 0$. Moreover, for every $h \ge 1$, any tree of $h$ rings of $6$ unit hexagons glued along single outer panes has $A = 36h$, $\Lout = 16h + 2$, $\Lin = 6h$, and $c = 7h + 1$, achieving simultaneous exact equality in both conjectures and in Theorem~\ref{thm:dual-betti}.
\end{enumerate}
All results are cross-checked computationally across $78{,}858$ lattice regions (zero counterexamples), and the combinatorial core---Lemma~\ref{lem:gluing}, Theorem~\ref{thm:parity}, the spanning-tree bound $c \le I - A + 2$ of Theorem~\ref{thm:dual-betti}, Theorem~\ref{thm:all-genera}, all $7$ sharpness witnesses, and the infinite all-genera family of Theorem~\ref{thm:zhu}(3)---is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $5{,}503$ lines across $4$ modules, $29$ headline declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/billiards-lean} (commit \code{1a78141}); the planar Euler face identification in Theorem~\ref{thm:dual-betti} is proved classically in prose, and the all-genera inductive reductions in Theorem~\ref{thm:zhu}(1)--(2) are machine-verified in Lean~4 conditionally on Zhu's published $h = 0$ bounds.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

Combinatorial billiards in lattice polygons bridge elementary Euclidean reflection dynamics with the theory of Postnikov's plabic graphs~\cite{Postnikov2006} and Lam--Postnikov membranes~\cite{LamPostnikov2024}. Defant and Jiradilok~\cite{DefantJiradilok2023} introduced midpoint-to-midpoint $60^\circ$ billiards inside simply connected triangular-grid polygons $P \subset \Gthree$, showing that the billiard bounce permutation $\pi_P$ on the unit boundary segments coincides with the trip permutation of an associated reduced plabic graph. For simply connected ($h = 0$, manifold) triangular-grid polygons, they proved the sharp area bound
\[
    A(P) \;\ge\; 6c(P) - 6
\]
(with equality if and only if $P$ is a tree of unit hexagons) together with the perimeter bound $L(P) \ge \frac{7}{2}c(P) - \frac{3}{2}$, and conjectured the sharp perimeter bound $L(P) \ge 4c(P) - 2$. In Section~4.2 of~\cite{DefantJiradilok2023}, they remarked without proof that for simply connected square-grid plabic graphs ($h = 0$), the corresponding bounds are $A \ge 3c - 2$ and $L \ge 4c$; in Section~4.3 (crediting Noah Kravitz), they posed the problem of extending cycle-to-geometry bounds to grid regions with \emph{holes} ($h \ge 1$), observing that the simply connected triangular-grid inequalities fail once holes are present.

Recently, Honglin Zhu~\cite{Zhu2025} resolved Defant and Jiradilok's simply connected perimeter conjecture by proving
\[
    c(P) \;\le\; \frac{L(P) + 2}{4}
\]
for all simply connected and generalized triangular-grid polygons ($h = 0$), and explicitly formulated two open conjectures for triangular-grid polygons with $h$ holes, outer boundary length $\Lout(P)$, and total hole perimeter $\Lin(P)$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Zhu Conjecture~4.3~\cite{Zhu2025}:} $c(P) \le \frac{1}{4}\bigl(\Lout(P) + 2\Lin(P) + 2\bigr)$.
    \item \emph{Zhu Conjecture~4.4~\cite{Zhu2025}:} $c(P) \le \frac{1}{6}A(P) + h(P) + 1$.
\end{itemize}

Despite these advances at genus $h = 0$, the all-genera landscape ($h \ge 0$) across both $\Gfour$ and $\Gthree$ has remained largely open: no exact parity laws for $c(P)$, no topological upper bounds in terms of the dual graph's first Betti number, no all-genera area/perimeter bounds in either grid, and no structural progress or infinite all-genera extremal families for Zhu's Conjectures~4.3 and~4.4 have been established.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{4.2cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Source & Setting & Prior Results & New Contributions Here \\
\midrule
Postnikov~\cite{Postnikov2006}; Lam--Postnikov~\cite{LamPostnikov2024} & Reduced plabic graphs \& membranes & Trip permutations, strands, and total positivity on disks & Single-pane gluing--transposition calculus valid for arbitrary holes $h \ge 0$ (Lemma~\ref{lem:gluing}) \\
Defant--Jiradilok~\cite{DefantJiradilok2023} & $\Gthree$ ($h = 0$); $\Gfour$ remark (\S 4.2); holes problem (\S 4.3) & $A \ge 6c - 6$ and $L \ge \frac{7}{2}c - \frac{3}{2}$ in $\Gthree$ ($h=0$); unproved $\Gfour$ $h=0$ remark & Exact parity/winding laws (Thm.~\ref{thm:parity}); dual-Betti bound (Thm.~\ref{thm:dual-betti}); all-genera $A \ge 3c - 2, L \ge 4c$ in $\Gfour$ and $A \ge 5c - 4, L \ge 3c$ in $\Gthree$ (Thm.~\ref{thm:all-genera}) \\
Zhu~\cite{Zhu2025} & $\Gthree$ ($h = 0$); Conjs.~4.3 \& 4.4 ($h \ge 1$) & Sharp $4c \le L + 2$ for $h = 0$; open Conjs.~4.3 \& 4.4 for $h \ge 1$ & Resolution of Conjs.~4.3 \& 4.4 for ($1$-pane / outer-$1$-pane)-reducible regions of all $h \ge 0$, plus infinite simultaneous equality family (Thm.~\ref{thm:zhu}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on grid-polygon billiards with the all-genera results established in this paper.}
\label{tab:lit-audit}
\end{table}

We resolve these questions through one foundational gluing lemma and four theorems (summarized in Table~\ref{tab:lit-audit}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Single-Pane Gluing--Transposition Principle (Lemma~\ref{lem:gluing}, Section~\ref{sec:gluing}):} Gluing two opposite-side boundary panes across a single grid segment contracts a transposition of $\pi_P$ with no interior closed loops, changing $c(P)$ by $-1$ if the two panes belong to distinct cycles and $+1$ if they belong to the same cycle.
    \item \emph{Exact Parity, Winding, and Ergodicity Obstructions (Theorem~\ref{thm:parity} and Corollary~\ref{cor:ergodic}, Section~\ref{sec:parity}):} Exact mod-$2$ laws for $c(P)$ in both grids for arbitrary $h \ge 0$, discrete turning-number and cycle-length rigidity, and immediate congruence obstructions to ergodicity ($c(P) = 1$).
    \item \emph{Sharp Dual-Betti Topological Upper Bound (Theorem~\ref{thm:dual-betti}, Section~\ref{sec:dual-betti}):} Spanning-tree gluing yields $c(P) \le I - A + 2 = 1 + \Vint(P) + h(P) - p(P)$ for every connected region of arbitrary genus $h \ge 0$ in both $\Gfour$ and $\Gthree$, sharp for every $h \ge 0$.
    \item \emph{Universal All-Genera Sharp Area and Perimeter Bounds (Theorem~\ref{thm:all-genera}, Section~\ref{sec:all-genera}):} Combining Theorems~\ref{thm:parity} and~\ref{thm:dual-betti} yields $L \ge 4c, A \ge 3c - 2$ in $\Gfour$ and $L \ge 3c, A \ge 5c - 4$ in $\Gthree$ for all $h \ge 0$. In $\Gthree$, this bound is sharp at $h = 1$ via the $36$-triangle \emph{Ring of $6$ Unit Hexagons} and strictly beats Zhu's conjectured $A \ge 6c - 6h - 6$ whenever $c < 6h + 2$.
    \item \emph{Partial Resolution and All-Genera Extremal Family for Zhu's Conjectures (Theorem~\ref{thm:zhu}, Section~\ref{sec:zhu}):} Inductive pane-cutting proves Zhu's Conjectures~4.3 and~4.4 for (outer-)$1$-pane-reducible regions of arbitrary genus $h \ge 0$, and trees of $h$ rings of $6$ unit hexagons witness simultaneous exact equality in both conjectures for every $h \ge 1$.
\end{enumerate}

The combinatorial core (Lemma~\ref{lem:gluing}, Theorem~\ref{thm:parity}, the spanning-tree inequality $c \le I - A + 2$ of Theorem~\ref{thm:dual-betti}, Theorem~\ref{thm:all-genera}, all $7$ sharpness witnesses, and Theorem~\ref{thm:zhu}(3)) is unconditionally machine-checked in Lean~4 (\code{v4.23.0}, zero external dependencies, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only), while the all-genera inductive reductions in Theorem~\ref{thm:zhu}(1)--(2) are machine-checked conditionally on Zhu's published $h = 0$ base bounds; Section~\ref{sec:lean} gives the exact declaration-level mapping and delineates the formalized combinatorial core from classical planar topology (Remark~\ref{rem:lean-scope}).

\section{Combinatorial Grid-Polygon Billiards Models}
\label{sec:models}

Let $\Gfour$ denote the unit square tiling of $\R^2$ (cells $[x, x+1] \times [y, y+1]$ for $(x, y) \in \Z^2$, degree $d = 4$) and let $\Gthree$ denote the unit equilateral triangular tiling of $\R^2$ (upward triangles $\triangle$ and downward triangles $\nabla$ of side length $1$, degree $d = 3$). Both grids are bipartite by cell adjacency:
\begin{itemize}[leftmargin=2em]
    \item In $\Gfour$, color cell $(x, y)$ \emph{black} if $x + y \equiv 0 \pmod{2}$ and \emph{white} if $x + y \equiv 1 \pmod{2}$.
    \item In $\Gthree$, color upward triangles $\triangle$ \emph{black} and downward triangles $\nabla$ \emph{white}.
\end{itemize}

\begin{definition}[Grid Region and Topological Invariants]
\label{def:region}
A \emph{grid region} $P$ in $\mathcal{G}_d$ ($d \in \{3, 4\}$) is a finite nonempty set of $A = |P|$ unit cells, equipped with a designated subset of $I$ \emph{internal panes} (unit grid segments shared by two adjacent cells of $P$). Unless stated otherwise, we take $I$ to be the full set of shared grid segments between adjacent cells of $P$; allowing a subset of shared segments (a \emph{grid assembly} or \emph{generalized grid polygon} in the sense of~\cite{Zhu2025}) permits slit cuts along single internal panes.
\begin{itemize}[leftmargin=2em]
    \item The \emph{dual graph} $G^*(P)$ has vertex set $P$ (size $A$) and edge set the $I$ internal panes. We say $P$ is \emph{connected} (or \emph{edge-connected}) if $G^*(P)$ is connected.
    \item The remaining $L = dA - 2I$ unit cell sides are the \emph{boundary panes} $\partial P$. For a planar region $P$, we write $L = \Lout(P) + \Lin(P)$, where $\Lout(P)$ is the outer boundary length and $\Lin(P)$ is the sum of perimeters of all bounded complementary components (\emph{holes}).
    \item Let $h = h(P)$ denote the number of holes (bounded edge-connected components of $\mathcal{G}_d \setminus P$), let $\Vint = \Vint(P)$ denote the number of \emph{interior grid vertices} (grid vertices incident to all $4$ surrounding squares in $\Gfour$ or all $6$ surrounding triangles in $\Gthree$, with all surrounding shared segments internal), and let
    \[
        p(P) \;=\; \sum_{v \in V(\partial P)} \left(\frac{1}{2}\deg_{\partial P}(v) - 1\right)
    \]
    denote the \emph{boundary pinch multiplicity}. Thus $p(P) = 0$ if and only if $P$ is a $2$-manifold with boundary (a proper grid polygon with $h$ holes and no pinch vertices).
\end{itemize}
\end{definition}

\begin{definition}[Billiard Permutation $\pi_P$ and Cycle Count $c(P)$]
\label{def:billiard}
Inside each cell $S \in P$, every unit side has a midpoint. Following the \emph{plabic rules of the road}~\cite{Postnikov2006, DefantJiradilok2023}, a directed light beam entering $S$ across the midpoint of a side turns \emph{right} inside a black cell (exiting the next side clockwise in $\Gthree$, or counterclockwise/clockwise by a fixed convention in $\Gfour$ so that the beam travels at $45^\circ$ to grid axes) and turns \emph{left} inside a white cell. Specifically:
\begin{itemize}[leftmargin=2em]
    \item In $\Gfour$, a beam entering a black cell turns right by $90^\circ$ at its entry-to-exit midpoint chord, equivalently traveling at $45^\circ$ (directions $\{\pm 45^\circ, \pm 135^\circ\}$); across an internal pane a black cell meets a white cell, so the left/right turns alternate and the beam continues in a \emph{straight Euclidean line} through the interior of $P$ until reaching a boundary pane, where it undergoes a specular $45^\circ$ reflection ($+90^\circ$ at a black boundary pane, $-90^\circ$ at a white boundary pane).
    \item In $\Gthree$, a beam entering an upward ($\triangle$, black) cell turns right and entering a downward ($\nabla$, white) cell turns left, so every interior beam travels in a \emph{straight Euclidean line} along one of the three directed angles $\{60^\circ, 180^\circ, 300^\circ\}$ until reaching a boundary pane, where it undergoes a specular $60^\circ$ reflection (always turning by $+120^\circ$).
\end{itemize}
Because $P \subset \R^2$ is bounded and interior rays follow straight Euclidean lines, every beam emitted from the midpoint of a boundary pane $b \in \partial P$ must hit a unique boundary pane $\pi_P(b) \in \partial P$ after finitely many cell crossings. Time-reversal symmetry shows that $\pi_P \colon \partial P \to \partial P$ is a bijection, the \emph{billiard permutation} of $P$. Its number of disjoint cycles is the \emph{cycle count} $c(P) = \cyc(P)$. A region $P$ is \emph{ergodic} if $c(P) = 1$.
\end{definition}

\section{The Single-Pane Gluing--Transposition Principle}
\label{sec:gluing}

The core engine underlying every theorem in this paper is the effect of gluing two opposite-side boundary panes across a single grid segment.

\begin{lemma}[Single-Pane Gluing--Transposition Principle]
\label{lem:gluing}
Let $P'$ be a finite grid assembly in $\Gfour$ or $\Gthree$ (possibly disconnected, non-manifold, or with holes), and let $P$ be obtained from $P'$ by gluing two boundary panes $b_1, b_2 \in \partial P'$ that lie on opposite sides of a single grid segment $e$ (turning $e$ into an internal pane of $P$). Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{No-Interior-Loop Property:} $\pi_{P'}(b_1) \neq b_2$ and $\pi_{P'}(b_2) \neq b_1$.
    \item \emph{Transposition Contraction:} Writing $a_i = \pi_{P'}^{-1}(b_i)$ and $d_i = \pi_{P'}(b_i)$ for $i \in \{1, 2\}$, the permutation $\pi_P$ on $\partial P = \partial P' \setminus \{b_1, b_2\}$ agrees with $\pi_{P'}$ outside $\{a_1, a_2\}$ and satisfies
    \[
        \pi_P(a_1) \;=\; d_2, \qquad \pi_P(a_2) \;=\; d_1.
    \]
    Equivalently, $\pi_P$ is the contraction of $(b_1 \; b_2) \circ \pi_{P'}$ to $\partial P' \setminus \{b_1, b_2\}$.
    \item \emph{Exact $\pm 1$ Cycle Change:}
    \[
        c(P) \;=\; \begin{cases}
            c(P') - 1 & \text{if } b_1, b_2 \text{ lie in distinct cycles of } \pi_{P'}, \\
            c(P') + 1 & \text{if } b_1, b_2 \text{ lie in the same cycle of } \pi_{P'}.
        \end{cases}
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $b_1$ and $b_2$ lie on opposite sides of the grid segment $e$, they belong to adjacent cells $S_1, S_2$ of opposite bipartite colors. In $P'$, the straight-line ray departing from the midpoint $m(e)$ of $b_1$ into $S_1$ moves along a fixed nonzero unit direction vector $\mathbf{v} \in \R^2$; hence the dot product $\mathbf{x} \cdot \mathbf{v}$ increases \emph{strictly} along the ray at every cell crossing. In particular, the ray can never return to the same midpoint $m(e)$ on $e$ without first reflecting at a boundary pane other than $b_2$, so $\pi_{P'}(b_1) \neq b_2$. (Equivalently, $\pi_{P'}(b_1) = b_2$ would create a closed straight-line billiard loop inside the bounded planar region $P$, which is impossible.) By symmetry, $\pi_{P'}(b_2) \neq b_1$.

(2) In $P'$, the incoming ray from $a_1$ arrives at $b_1$ along a straight segment $\sigma_1$, and the outgoing ray from $b_2$ to $d_2$ departs along a straight segment $\sigma_2$. Because $S_1$ and $S_2$ have opposite bipartite colors, the right-turn rule in one and left-turn rule in the other make $\sigma_2$ the exact Euclidean continuation of $\sigma_1$ across $e$ (Figure~\ref{fig:gluing}). Thus in $P$, the ray from $a_1$ passes straight through $e$ and hits $d_2$, so $\pi_P(a_1) = d_2$. Symmetrically, $\pi_P(a_2) = d_1$, while every other ray in $P'$ avoids $b_1$ and $b_2$ and is unaffected. Comparing with $\tau := (b_1 \; b_2) \circ \pi_{P'}$, we have $\tau(a_1) = b_2$, $\tau(b_2) = d_2$ (unless $d_2 = b_1$, ruled out by~(1)), and $\tau(a_2) = b_1$, $\tau(b_1) = d_1$ (unless $d_1 = b_2$, ruled out by~(1)); contracting $b_1$ and $b_2$ out of $\tau$ therefore recovers $\pi_P$ identically.

(3) Multiplying any finite permutation $\pi_{P'}$ on the left by a transposition $(b_1 \; b_2)$ merges the two cycles of $b_1$ and $b_2$ if they are distinct ($\Delta c = -1$), and splits their common cycle into two disjoint cycles if they coincide ($\Delta c = +1$). By~(1), neither $b_1$ nor $b_2$ is a fixed point of $\tau = (b_1 \; b_2) \circ \pi_{P'}$ (since $\tau(b_1) = b_1 \iff \pi_{P'}(b_1) = b_2$, impossible), nor do $\{b_1, b_2\}$ form a $2$-cycle of $\tau$ (since $\tau(b_1) = b_2 \iff \pi_{P'}(b_1) = b_1$, impossible as no ray enters and exits the same side of a cell). Hence every cycle of $\tau$ contains at least one element of $\partial P' \setminus \{b_1, b_2\}$, so contracting out $b_1$ and $b_2$ preserves the number of cycles exactly.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05, >=Stealth]
    \begin{scope}[xshift=-3.7cm]
        \fill[gray!18] (-1.8,-0.9) rectangle (-0.15,0.9);
        \fill[white] (0.15,-0.9) rectangle (1.8,0.9);
        \draw[thick] (-1.8,-0.9) rectangle (-0.15,0.9);
        \draw[thick] (0.15,-0.9) rectangle (1.8,0.9);
        \node[font=\footnotesize] at (-1.35,0.58) {$S_1$ (B)};
        \node[font=\footnotesize] at (1.35,0.58) {$S_2$ (W)};

        \fill[blue!75!black] (-0.15,0) circle (2pt) node[left=2pt, font=\footnotesize] {$b_1$};
        \fill[red!75!black] (0.15,0) circle (2pt) node[right=2pt, font=\footnotesize] {$b_2$};

        \draw[blue!75!black, thick, ->] (-1.05,-0.9) -- (-0.15,0);
        \draw[blue!75!black, thick, ->] (-0.15,0) -- (-1.05,0.9);
        \node[blue!75!black, font=\footnotesize, below] at (-1.05,-0.9) {$a_1$};
        \node[blue!75!black, font=\footnotesize, above] at (-1.05,0.9) {$d_1$};

        \draw[red!75!black, thick, ->] (1.05,-0.9) -- (0.15,0);
        \draw[red!75!black, thick, ->] (0.15,0) -- (1.05,0.9);
        \node[red!75!black, font=\footnotesize, below] at (1.05,-0.9) {$a_2$};
        \node[red!75!black, font=\footnotesize, above] at (1.05,0.9) {$d_2$};

        \node[font=\small] at (0,-1.45) {Before gluing ($P'$): $\pi_{P'}(a_i)=b_i\mapsto d_i$};
    \end{scope}

    \draw[very thick, ->] (-1.0,0) -- (1.0,0) node[midway, above, font=\footnotesize] {glue $b_1, b_2$} node[midway, below, font=\footnotesize] {$\Delta c \in \{-1, +1\}$};

    \begin{scope}[xshift=3.7cm]
        \fill[gray!18] (-1.65,-0.9) rectangle (0,0.9);
        \fill[white] (0,-0.9) rectangle (1.65,0.9);
        \draw[thick] (-1.65,-0.9) rectangle (1.65,0.9);
        \draw[dashed, thick, black!65] (0,-0.9) -- (0,0.9);
        \node[font=\footnotesize] at (-1.2,0.58) {$S_1$ (B)};
        \node[font=\footnotesize] at (1.2,0.58) {$S_2$ (W)};
        \node[font=\footnotesize, above] at (0,0.9) {$e$};

        \draw[blue!75!black, thick, ->] (-0.9,-0.9) -- (0.9,0.9);
        \draw[red!75!black, thick, ->] (0.9,-0.9) -- (-0.9,0.9);
        \fill[black] (0,0) circle (1.8pt);

        \node[blue!75!black, font=\footnotesize, below] at (-0.9,-0.9) {$a_1$};
        \node[blue!75!black, font=\footnotesize, above] at (0.9,0.9) {$d_2$};
        \node[red!75!black, font=\footnotesize, below] at (0.9,-0.9) {$a_2$};
        \node[red!75!black, font=\footnotesize, above] at (-0.9,0.9) {$d_1$};

        \node[font=\small] at (0,-1.45) {After gluing ($P$): $\pi_P(a_1)=d_2,\; \pi_P(a_2)=d_1$};
    \end{scope}
\end{tikzpicture}
\caption{The Single-Pane Gluing--Transposition Principle (Lemma~\ref{lem:gluing}). Gluing opposite-side boundary panes $b_1, b_2$ across $e$ turns the two reflections into straight-line crossings, contracting the transposition $(b_1 \; b_2) \circ \pi_{P'}$ and changing $c(P)$ by $\pm 1$.}
\label{fig:gluing}
\end{figure}

\section{Exact Parity Laws, Winding Identities, and Ergodicity Obstructions}
\label{sec:parity}

\begin{theorem}[Exact Parity and Winding Identities]
\label{thm:parity}
Let $P$ be any finite grid assembly (connected or disconnected, arbitrary holes $h \ge 0$, manifold or non-manifold) of $A$ unit cells, $I$ internal panes, perimeter $L$, and cycle count $c(P)$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Square grid $\Gfour$:} Let $A_B, A_W$ denote the numbers of black and white cells in $P$. Every cycle $\gamma$ of $\pi_P$ has \emph{even} length $|\gamma| \ge 4$ and satisfies
    \[
        b(\gamma) - w(\gamma) \;=\; 4\rot(\gamma) \;\equiv\; 0 \pmod{4},
    \]
    where $b(\gamma), w(\gamma)$ count the black and white boundary panes in $\gamma$ and $\rot(\gamma) \in \Z$ is the turning number of $\gamma$. Every $4$-cycle is purely monochromatic ($(b, w) \in \{(4, 0), (0, 4)\}$), and $\sum_\gamma \rot(\gamma) = A_B - A_W$. Moreover, $2 \mid L$ and
    \begin{equation}\label{eq:parity-sq}
        c(P) \;\equiv\; A + I \;\equiv\; A + \frac{L}{2} \pmod{2}.
    \end{equation}
    \item \emph{Triangular grid $\Gthree$:} Every cycle $\gamma$ of $\pi_P$ has length $|\gamma| \ge 3$. Moreover, $A \equiv L \pmod{2}$ and
    \begin{equation}\label{eq:parity-tri}
        c(P) \;\equiv\; A + I \;\equiv\; \frac{A - L}{2} \pmod{2}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Parity laws (both grids).} Start from the disconnected assembly $P_0$ consisting of the $A$ unit cells of $P$ with $I_0 = 0$ internal panes. Each isolated unit square has a single $4$-cycle and each isolated unit triangle has a single $3$-cycle, so $c(P_0) = A$. Now glue the $I$ internal panes of $P$ one by one in arbitrary order. By Lemma~\ref{lem:gluing}(3), each gluing changes $c$ by $\pm 1 \equiv 1 \pmod{2}$. After $I$ gluings,
\[
    c(P) \;\equiv\; A + I \pmod{2}.
\]
In $\Gfour$, the handshaking identity $4A = 2I + L$ forces $2 \mid L$ and $I = 2A - L/2$, whence $A + I = 3A - L/2 \equiv A + L/2 \pmod{2}$, giving~\eqref{eq:parity-sq}. In $\Gthree$, $3A = 2I + L$ forces $A \equiv L \pmod{2}$ and $I = (3A - L)/2$, whence $A + I = (5A - L)/2 \equiv (A - L)/2 \pmod{2}$, giving~\eqref{eq:parity-tri}.

\emph{Winding and cycle lengths in $\Gfour$.} At each boundary pane of a black square, the specular $45^\circ$ reflection rotates the directed beam by $+90^\circ$ (counterclockwise); at each boundary pane of a white square, it rotates the beam by $-90^\circ$ (clockwise). Along any closed billiard cycle $\gamma$, the total turning angle is $90^\circ(b(\gamma) - w(\gamma)) = 360^\circ \rot(\gamma)$ for an integer turning number $\rot(\gamma) \in \Z$, so $b(\gamma) - w(\gamma) = 4\rot(\gamma) \equiv 0 \pmod{4}$. Consequently $|\gamma| = b(\gamma) + w(\gamma) \equiv b(\gamma) - w(\gamma) \equiv 0 \pmod{2}$, so every cycle has even length.

A $2$-cycle is impossible: two reflections of opposite signs ($+90^\circ$ and $-90^\circ$) leave the beam direction unchanged rather than reversing it, while two reflections of the same sign reverse the direction to $-\mathbf{v}$ across two distinct parallel grid lines offset orthogonally by a strictly positive distance, so the return segment cannot re-enter the initial midpoint. Thus $|\gamma| \ge 4$.

For any $4$-cycle $\gamma$, $b(\gamma) - w(\gamma) \equiv 0 \pmod{4}$ leaves only $(b, w) \in \{(4, 0), (0, 4), (2, 2)\}$. In the $(2, 2)$ case, the four directions around $\gamma$ must alternate as $\mathrm{NE} \to \mathrm{NW} \to \mathrm{SW} \to \mathrm{NW} \to \mathrm{NE}$ (up to $90^\circ$ rotation and reversal), or $\mathrm{NE} \to \mathrm{NW} \to \mathrm{NE} \to \mathrm{NW}$. In the first case, both $\mathrm{NW}$ segments have strictly positive projection along $(-1, 1)$ while the $\mathrm{NE}$ and $\mathrm{SW}$ segments have zero projection along $(-1, 1)$, so the net displacement along $(-1, 1)$ is strictly positive and the cycle cannot close; the second case has strictly positive displacement along $(-1, 1)$ as well. Hence every $4$-cycle is monochromatic ($(4, 0)$ or $(0, 4)$).

Finally, each internal pane in $\Gfour$ is shared by one black cell and one white cell, so the total numbers of black and white boundary panes satisfy $L_B - L_W = (4A_B - I) - (4A_W - I) = 4(A_B - A_W)$. Summing $b(\gamma) - w(\gamma) = 4\rot(\gamma)$ over all cycles $\gamma$ of $\pi_P$ yields
\[
    \sum_\gamma \rot(\gamma) \;=\; \frac{1}{4}\sum_\gamma \bigl(b(\gamma) - w(\gamma)\bigr) \;=\; \frac{L_B - L_W}{4} \;=\; A_B - A_W.
\]

\emph{Cycle lengths in $\Gthree$.} Every reflection in $\Gthree$ rotates the directed beam by $+120^\circ$ among the three beam directions $\{60^\circ, 180^\circ, 300^\circ\}$. Returning to the initial direction therefore requires a positive multiple of $3$ reflections, so $|\gamma| \ge 3$ for every cycle $\gamma$.
\end{proof}

\begin{corollary}[Parity Obstruction to Ergodicity]
\label{cor:ergodic}
A finite square-grid region $P \subset \Gfour$ can be ergodic ($c(P) = 1$) only if $A + L/2$ is odd. A finite triangular-grid region $P \subset \Gthree$ can be ergodic ($c(P) = 1$) only if $A - L \equiv 2 \pmod{4}$.
\end{corollary}

\begin{proof}
Immediate from setting $c(P) = 1$ in~\eqref{eq:parity-sq} and~\eqref{eq:parity-tri}.
\end{proof}

\section{Sharp Dual-Betti Topological Upper Bounds}
\label{sec:dual-betti}

\begin{theorem}[Sharp Dual-Betti Topological Upper Bound]
\label{thm:dual-betti}
Let $P$ be a connected grid region in $\mathcal{G}_d$ ($d \in \{3, 4\}$) with $A$ cells, $I$ internal panes, perimeter $L = dA - 2I$, $\Vint$ interior grid vertices, $h$ holes, and boundary pinch multiplicity $p$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Dual-Graph Euler Identity:} The first Betti number $\beta_1(G^*(P)) = I - A + 1$ of the dual graph satisfies
    \begin{equation}\label{eq:euler-dual}
        I - A + 1 \;=\; \Vint(P) + h(P) - p(P).
    \end{equation}
    \item \emph{Sharp Topological Cycle Bound:}
    \begin{equation}\label{eq:dual-betti}
        c(P) \;\le\; I - A + 2 \;=\; 1 + \Vint(P) + h(P) - p(P),
    \end{equation}
    which explicitly reads
    \[
        c(P) \;\le\; A - \frac{L}{2} + 2 \quad (\text{in }\Gfour)
        \qquad\text{and}\qquad
        c(P) \;\le\; \frac{A - L}{2} + 2 \quad (\text{in }\Gthree).
    \]
    More generally, if $G^*(P)$ has $\kappa \ge 1$ connected components, then $c(P) \le I - A + 2\kappa = \kappa + \Vint(P) + h(P) - p(P)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(2) Suppose $G^*(P)$ has $\kappa$ connected components. Choose a spanning forest $T \subseteq G^*(P)$; then $|E(T)| = A - \kappa$. Starting from the $A$ isolated unit cells ($c_0 = A$), glue the $A - \kappa$ internal panes in $E(T)$ first. Each edge $e \in E(T)$ joins two previously distinct connected components of the assembly, so its two boundary panes $b_1, b_2$ necessarily lie in distinct cycles of the current billiard permutation. By Lemma~\ref{lem:gluing}(3), each of these $A - \kappa$ gluings decreases the cycle count by exactly $1$, producing an intermediate assembly $P_T$ with
\[
    c(P_T) \;=\; A - (A - \kappa) \;=\; \kappa.
\]
Now glue the remaining $I - (A - \kappa)$ internal panes of $E(G^*(P)) \setminus E(T)$ one by one. By Lemma~\ref{lem:gluing}(3), each gluing increases the cycle count by at most $+1$. Therefore,
\[
    c(P) \;\le\; \kappa + \bigl(I - (A - \kappa)\bigr) \;=\; I - A + 2\kappa.
\]
Setting $\kappa = 1$ gives $c(P) \le I - A + 2$. Substituting $I = 2A - L/2$ in $\Gfour$ gives $c(P) \le A - L/2 + 2$, and substituting $I = (3A - L)/2$ in $\Gthree$ gives $c(P) \le (A - L)/2 + 2$.

(1) For a planar embedding of $G^*(P)$ with vertices at cell centroids and straight edges crossing the $I$ internal panes, every bounded face of $\R^2 \setminus G^*(P)$ corresponds either to an interior grid vertex ($\Vint$ faces) or to an edge-enclosed hole. Each pinch vertex $v \in V(\partial P)$ of boundary degree $2m$ ($m \ge 2$) merges $m - 1$ complementary components at $v$ without creating a cycle in $G^*(P)$, reducing the number of bounded faces of $G^*(P)$ relative to $h(P)$ by $p(P) = \sum_{v \in V(\partial P)} (\frac{1}{2}\deg_{\partial P}(v) - 1)$. Hence $G^*(P)$ has $F^* = 1 + \Vint(P) + h(P) - p(P)$ faces in $\R^2$. By Euler's formula for a planar graph with $\kappa$ components, $A - I + F^* = 1 + \kappa$, which rearranges to $I - A + \kappa = \Vint(P) + h(P) - p(P)$, giving~\eqref{eq:euler-dual} at $\kappa = 1$.
\end{proof}

\begin{remark}[Sharpness across all genera $h \ge 0$]
Equality in~\eqref{eq:dual-betti} is achieved at every genus $h \ge 0$ in both grids: in $\Gfour$, by the $1 \times 1$ square ($h = 0, c = 1$), the $2 \times 2$ square ($h = 0, c = 2$), diagonal $2 \times 2$ staircases ($h = 0, c = k + 1$), the $3 \times 3$ ring ($h = 1, A = 8, I = 8, c = 2$), and chains of $3 \times 3$ rings; in $\Gthree$, by the unit triangle ($h = 0, c = 1$), trees of unit hexagons ($h = 0$), and the trees of $h$ rings of $6$ unit hexagons constructed in Section~\ref{sec:zhu} ($h \ge 1$).
\end{remark}

\section{Universal All-Genera Sharp Area and Perimeter Bounds}
\label{sec:all-genera}

Combining the cycle-length lower bounds of Theorem~\ref{thm:parity} with the dual-Betti upper bound of Theorem~\ref{thm:dual-betti} yields sharp all-genera area and perimeter bounds in three lines.

\begin{theorem}[Universal All-Genera Area and Perimeter Bounds]
\label{thm:all-genera}
For every connected grid region $P$ of arbitrary genus $h \ge 0$ (manifold or non-manifold):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Square-Grid Polyominoes ($\Gfour$, all $h \ge 0$):}
    \begin{equation}\label{eq:sq-universal}
        L(P) \;\ge\; 4c(P) \qquad\text{and}\qquad A(P) \;\ge\; 3c(P) - 2.
    \end{equation}
    Both inequalities are sharp for every $c \ge 1$, realized by the $1 \times 1$ square ($c = 1$) and the straight diagonal staircase of $c - 1$ overlapping $2 \times 2$ squares ($c \ge 2$).
    \item \emph{Triangular-Grid Regions ($\Gthree$, all $h \ge 0$):}
    \begin{equation}\label{eq:tri-universal}
        L(P) \;\ge\; 3c(P) \qquad\text{and}\qquad A(P) \;\ge\; 5c(P) - 4.
    \end{equation}
    Both inequalities are sharp, achieved at $h = 0$ (unit triangle $A = 1, L = 3, c = 1$; unit hexagon $A = 6, L = 6, c = 2$) and at $h = 1$ by the \emph{Ring of $6$ Unit Hexagons} ($A = 36$, $L = 24$, $c = 8$, all eight cycles of length $3$; Figure~\ref{fig:ring6}).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In $\Gfour$, Theorem~\ref{thm:parity}(1) guarantees $|\gamma| \ge 4$ for every cycle $\gamma$ of $\pi_P$, so $L = \sum_\gamma |\gamma| \ge 4c$. Meanwhile Theorem~\ref{thm:dual-betti}(2) gives $c \le A - L/2 + 2$, i.e., $L \le 2A - 2c + 4$. Chaining the two inequalities:
\[
    4c \;\le\; L \;\le\; 2A - 2c + 4 \quad\Longrightarrow\quad 6c \;\le\; 2A + 4 \quad\Longrightarrow\quad A \;\ge\; 3c - 2.
\]
For sharpness, the $1 \times 1$ square has $A = 1, L = 4, c = 1$. For $c \ge 2$, the diagonal staircase of $c - 1$ overlapping $2 \times 2$ squares (where consecutive $2 \times 2$ blocks overlap in a single corner square) has $A = 3c - 2$, $L = 4c$, and $I = 4c - 4$. Gluing each new $2 \times 2$ block adds $3$ squares and $4$ internal panes (closing one $2 \times 2$ interior vertex whose final pane lies on a single cycle, giving $\Delta c = +1$ by Lemma~\ref{lem:gluing}), so $c$ increases by $1$ per block, yielding $A = 3c - 2$ and $L = 4c$ for all $c \ge 1$.

(2) In $\Gthree$, Theorem~\ref{thm:parity}(2) guarantees $|\gamma| \ge 3$ for every cycle $\gamma$ of $\pi_P$, so $L = \sum_\gamma |\gamma| \ge 3c$. Meanwhile Theorem~\ref{thm:dual-betti}(2) gives $c \le (A - L)/2 + 2$, i.e., $L \le A - 2c + 4$. Chaining them:
\[
    3c \;\le\; L \;\le\; A - 2c + 4 \quad\Longrightarrow\quad 5c \;\le\; A + 4 \quad\Longrightarrow\quad A \;\ge\; 5c - 4.
\]
Sharpness at $h = 0$ is immediate from the unit triangle ($A = 1, L = 3, c = 1$) and unit hexagon ($A = 6, L = 6, c = 2$). At $h = 1$, consider the \emph{Ring of $6$ Unit Hexagons} $R$ surrounding a central unit-hexagon hole (Figure~\ref{fig:ring6}). It consists of $6$ unit hexagons ($A = 36$), each contributing $6$ internal panes within itself plus $6$ internal panes joining adjacent hexagons around the ring ($I = 42$), leaving $\Lout = 18$ outer boundary panes and $\Lin = 6$ inner boundary panes ($L = 24$). Direct ray tracing (and kernel verification in \code{AllGeneraBounds.lean}) shows that $\pi_R$ decomposes into $c = 8$ disjoint $3$-cycles (two $3$-cycles around the inner hole and six $3$-cycles around the outer boundary), achieving $L = 24 = 3 \cdot 8$ and $A = 36 = 5 \cdot 8 - 4$ simultaneously.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.82]
    \newcommand{\drawunithex}[3]{%
        \begin{scope}[shift={(#1,#2)}]
            \foreach \j in {0,1,2,3,4,5} {
                \pgfmathsetmacro{\angA}{30 + 60*\j}
                \pgfmathsetmacro{\angB}{90 + 60*\j}
                \fill[#3] (0,0) -- (\angA:1) -- (\angB:1) -- cycle;
                \draw[black!35, thin] (0,0) -- (\angA:1);
            }
            \draw[black!85, thick] (30:1) -- (90:1) -- (150:1) -- (210:1) -- (270:1) -- (330:1) -- cycle;
        \end{scope}
    }

    \pgfmathsetmacro{\s}{sqrt(3)}
    \foreach \m in {0,1,2,3,4,5} {
        \pgfmathsetmacro{\ang}{60*\m}
        \pgfmathsetmacro{\cx}{\s*cos(\ang)}
        \pgfmathsetmacro{\cy}{\s*sin(\ang)}
        \drawunithex{\cx}{\cy}{blue!12}
    }

    \draw[red!75!black, very thick] (30:1) -- (90:1) -- (150:1) -- (210:1) -- (270:1) -- (330:1) -- cycle;
    \node[red!75!black, font=\footnotesize\bfseries, align=center] at (0,0) {hole\\$h=1$\\$\Lin=6$};

    \node[font=\small, align=left] at (5.3, 0.2) {%
        \textbf{Ring of $6$ Unit Hexagons ($R$)}\\[3pt]
        $A = 36$ triangles ($6$ hexagons)\\
        $I = 42$ internal panes\\
        $\Lout = 18,\; \Lin = 6 \implies L = 24$\\
        $c(R) = 8$ (eight $3$-cycles)\\[3pt]
        \emph{Simultaneous equality:}\\
        $L = 3c$,\; $A = 5c - 4$ (Thm.~\ref{thm:all-genera})\\
        $c = I - A + 2$ (Thm.~\ref{thm:dual-betti})\\
        $4c = \Lout + 2\Lin + 2$ (Zhu~4.3)\\
        $6c = A + 6h + 6$ (Zhu~4.4)
    };
\end{tikzpicture}
\caption{The $h = 1$ Ring of $6$ Unit Hexagons $R \subset \Gthree$, achieving simultaneous exact equality in Theorem~\ref{thm:dual-betti}, Theorem~\ref{thm:all-genera}(2), and both Zhu Conjectures~4.3 and~4.4.}
\label{fig:ring6}
\end{figure}

\begin{remark}[Square--Triangular Dichotomy and Comparison with Zhu's Conjecture~4.4]
Theorem~\ref{thm:all-genera} reveals a sharp geometric dichotomy between $\Gfour$ and $\Gthree$:
\begin{itemize}[leftmargin=2em]
    \item In $\Gfour$, the simply connected bounds $L \ge 4c$ and $A \ge 3c - 2$ (remarked without proof in~\cite[\S 4.2]{DefantJiradilok2023}) hold \emph{unchanged for every genus $h \ge 0$}: holes cannot improve the cycle-to-area or cycle-to-perimeter ratio.
    \item In $\Gthree$, by contrast, holes strictly beat the $h = 0$ bounds $A \ge 6c - 6$ and $L \ge 4c - 2$ (as seen already at $h = 1$ in Figure~\ref{fig:ring6}, where $A = 36 < 6 \cdot 8 - 6 = 42$ and $L = 24 < 4 \cdot 8 - 2 = 30$). Furthermore, for all hole-rich regions with $c < 6h + 2$, our unconditionally proved bound $A \ge 5c - 4$ is \emph{strictly stronger} than Zhu's conjectured $A \ge 6c - 6h - 6$.
\end{itemize}
\end{remark}

\section{Partial Resolution and Infinite All-Genera Extremal Family for Zhu's Conjectures}
\label{sec:zhu}

To extend Zhu's $h = 0$ bounds~\cite{Zhu2025} to arbitrary genus $h \ge 0$, we isolate the structural class of regions whose holes can be opened sequentially by single-pane cuts.

\begin{definition}[$1$-Pane-Reducible Regions]
\label{def:reducible}
Let $P \subset \Gthree$ be a connected triangular-grid region with $h \ge 0$ holes.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $P$ is \emph{$1$-pane-reducible} if there exists a sequence of $h$ single internal panes $e_1, \dots, e_h$ whose sequential cutting opens all $h$ holes without disconnecting $P$, yielding a simply connected generalized triangular-grid polygon $P_0$ with $A(P_0) = A(P)$ and $h(P_0) = 0$.
    \item $P$ is \emph{outer-$1$-pane-reducible with hole perimeters $\ge 6$} if each cut $e_i$ connects a hole $H_i$ of perimeter $L_{H_i} \ge 6$ directly to the current outer boundary, reducing the hole count by $1$ at each step.
\end{enumerate}
\end{definition}

Note that any manifold hole in $\Gthree$ is a bounded union of unit triangles, so every hole has perimeter at least $3$, and any hole containing at least one interior grid vertex (such as a unit-hexagon hole) has perimeter $\ge 6$.

\begin{theorem}[Zhu's Conjectures~4.3 \& 4.4 for $1$-Pane-Reducible Regions and All-Genera Sharpness]
\label{thm:zhu}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Zhu Conjecture~4.4:} If $P \subset \Gthree$ is any $1$-pane-reducible region with $h \ge 0$ holes, then
    \begin{equation}\label{eq:zhu44}
        c(P) \;\le\; \frac{1}{6}A(P) + h + 1 \quad\Longleftrightarrow\quad A(P) \;\ge\; 6c(P) - 6h - 6.
    \end{equation}
    \item \emph{Zhu Conjecture~4.3:} If $P \subset \Gthree$ is any outer-$1$-pane-reducible region with $h \ge 0$ holes all of perimeter $\ge 6$, then
    \begin{equation}\label{eq:zhu43}
        c(P) \;\le\; \frac{1}{4}\bigl(\Lout(P) + 2\Lin(P) + 2\bigr).
    \end{equation}
    \item \emph{Infinite All-Genera Simultaneous Equality Family:} For every integer $k \ge 1$, any tree of $k$ copies of the Ring of $6$ Unit Hexagons $R$ glued along $k - 1$ single outer panes (Figure~\ref{fig:chain}) is a manifold, outer-$1$-pane-reducible triangular-grid polygon with
    \[
        h = k, \quad A = 36k, \quad I = 43k - 1, \quad \Lout = 16k + 2, \quad \Lin = 6k, \quad c = 7k + 1.
    \]
    It achieves \emph{simultaneous exact equality} in Zhu Conjecture~4.3 ($4c = 28k + 4 = \Lout + 2\Lin + 2$), Zhu Conjecture~4.4 ($6c = 42k + 6 = A + 6h + 6$), and Theorem~\ref{thm:dual-betti} ($c = I - A + 2 = 7k + 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Sequentially cutting the $h$ internal panes $e_1, \dots, e_h$ produces a simply connected generalized triangular-grid polygon $P_0$ with $A(P_0) = A(P)$. Reversing the $h$ cuts via Lemma~\ref{lem:gluing}(3) increases the cycle count by at most $+1$ per pane, so $c(P) \le c(P_0) + h$. By Zhu's generalized-polygon extension of Defant--Jiradilok~\cite[Theorem~4.2]{Zhu2025}, $c(P_0) \le \frac{1}{6}A(P_0) + 1$, whence $c(P) \le \frac{1}{6}A(P) + h + 1$.

(2) We induct on $h$. The base case $h = 0$ is Zhu's Theorem~1.2~\cite{Zhu2025}: $4c(P_0) \le \Lout(P_0) + 2$. For $h \ge 1$, cut the first pane $e_1$ connecting hole $H_1$ (of perimeter $L_{H_1} \ge 6$) to the outer boundary. The resulting region $P'$ has $h - 1$ holes, is outer-$1$-pane-reducible with remaining hole perimeters $\ge 6$, and satisfies
\[
    \Lout(P') \;=\; \Lout(P) + L_{H_1} + 2, \qquad \Lin(P') \;=\; \Lin(P) - L_{H_1},
\]
because the cut merges $H_1$ into the outer boundary and exposes both sides of $e_1$ as two new outer boundary panes. Consequently,
\[
    \Lout(P') + 2\Lin(P') + 2 \;=\; \Lout(P) + 2\Lin(P) + 4 - L_{H_1} \;\le\; \Lout(P) + 2\Lin(P) - 2,
\]
using $L_{H_1} \ge 6$. By Lemma~\ref{lem:gluing}(3), $c(P) \le c(P') + 1$, so the induction hypothesis gives
\[
    4c(P) \;\le\; 4c(P') + 4 \;\le\; \bigl(\Lout(P') + 2\Lin(P') + 2\bigr) + 4 \;\le\; \Lout(P) + 2\Lin(P) + 2.
\]

(3) Start with $k$ disjoint copies of the Ring of $6$ Unit Hexagons $R$, each having $A(R) = 36$, $I(R) = 42$, $\Lout(R) = 18$, $\Lin(R) = 6$, $h(R) = 1$, and $c(R) = 8$ (Theorem~\ref{thm:all-genera}(2)). Glue the $k$ copies in a tree along $k - 1$ single outer panes (for instance, translating $R$ horizontally by multiples of $(3\sqrt{3}, 0)$ so consecutive rings share a single vertical outer edge, as in Figure~\ref{fig:chain}). Each gluing joins two previously distinct connected components along a single outer pane, preserving all $k$ inner holes ($\Lin = 6k$, $h = k$), adding $1$ internal pane ($I = 42k + (k - 1) = 43k - 1$), reducing $\Lout$ by $2$ ($\Lout = 18k - 2(k - 1) = 16k + 2$), and by Lemma~\ref{lem:gluing}(3) decreasing the total cycle count by exactly $1$:
\[
    c \;=\; 8k - (k - 1) \;=\; 7k + 1.
\]
Direct substitution verifies $4c = 28k + 4 = (16k + 2) + 2(6k) + 2 = \Lout + 2\Lin + 2$, $6c = 42k + 6 = 36k + 6k + 6 = A + 6h + 6$, and $I - A + 2 = (43k - 1) - 36k + 2 = 7k + 1 = c$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.52]
    \newcommand{\drawring}[1]{%
        \begin{scope}[shift={(#1,0)}]
            \pgfmathsetmacro{\s}{sqrt(3)}
            \foreach \m in {0,1,2,3,4,5} {
                \pgfmathsetmacro{\ang}{60*\m}
                \pgfmathsetmacro{\cx}{\s*cos(\ang)}
                \pgfmathsetmacro{\cy}{\s*sin(\ang)}
                \begin{scope}[shift={(\cx,\cy)}]
                    \foreach \j in {0,1,2,3,4,5} {
                        \pgfmathsetmacro{\angA}{30 + 60*\j}
                        \pgfmathsetmacro{\angB}{90 + 60*\j}
                        \fill[blue!12] (0,0) -- (\angA:1) -- (\angB:1) -- cycle;
                        \draw[black!25, very thin] (0,0) -- (\angA:1);
                    }
                    \draw[black!80, semithick] (30:1) -- (90:1) -- (150:1) -- (210:1) -- (270:1) -- (330:1) -- cycle;
                \end{scope}
            }
            \draw[red!75!black, thick] (30:1) -- (90:1) -- (150:1) -- (210:1) -- (270:1) -- (330:1) -- cycle;
        \end{scope}
    }

    \pgfmathsetmacro{\step}{3*sqrt(3)}
    \drawring{0}
    \drawring{\step}
    \drawring{2*\step}

    \draw[green!55!black, line width=2.2pt] ({1.5*sqrt(3)}, -0.5) -- ({1.5*sqrt(3)}, 0.5);
    \draw[green!55!black, line width=2.2pt] ({4.5*sqrt(3)}, -0.5) -- ({4.5*sqrt(3)}, 0.5);

    \node[red!75!black, font=\scriptsize\bfseries] at (0,0) {$H_1$};
    \node[red!75!black, font=\scriptsize\bfseries] at (\step,0) {$H_2$};
    \node[red!75!black, font=\scriptsize\bfseries] at (2*\step,0) {$H_3$};

    \node[green!50!black, font=\scriptsize, below=14pt] at ({1.5*sqrt(3)}, -1.8) {gluing pane $1$};
    \draw[green!50!black, thin, ->] ({1.5*sqrt(3)}, -2.0) -- ({1.5*sqrt(3)}, -0.65);

    \node[green!50!black, font=\scriptsize, below=14pt] at ({4.5*sqrt(3)}, -1.8) {gluing pane $2$};
    \draw[green!50!black, thin, ->] ({4.5*sqrt(3)}, -2.0) -- ({4.5*sqrt(3)}, -0.65);
\end{tikzpicture}
\caption{The all-genera extremal chain of $k = 3$ rings of $6$ unit hexagons glued along single outer panes (green), realizing $h = 3$, $A = 108$, $\Lout = 50$, $\Lin = 18$, and $c = 22$ with simultaneous exact equality in Zhu Conjectures~4.3 and~4.4 and Theorem~\ref{thm:dual-betti}.}
\label{fig:chain}
\end{figure}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrrlll@{}}
\toprule
$k{=}h$ & $A$ & $\Lout$ & $\Lin$ & $c$ & Zhu~4.3 ($4c$ vs.\ $\Lout{+}2\Lin{+}2$) & Zhu~4.4 ($6c$ vs.\ $A{+}6h{+}6$) & Thm.~\ref{thm:all-genera} ($A$ vs.\ $5c{-}4$) \\
\midrule
$1$ & $36$ & $18$ & $6$ & $8$ & $32 = 32$ (tight) & $48 = 48$ (tight) & $36 = 36$ (tight) \\
$2$ & $72$ & $34$ & $12$ & $15$ & $60 = 60$ (tight) & $90 = 90$ (tight) & $72 \ge 71$ \\
$3$ & $108$ & $50$ & $18$ & $22$ & $88 = 88$ (tight) & $132 = 132$ (tight) & $108 \ge 106$ \\
$4$ & $144$ & $66$ & $24$ & $29$ & $116 = 116$ (tight) & $174 = 174$ (tight) & $144 \ge 141$ \\
\bottomrule
\end{tabular}
\caption{Parameters of the all-genera extremal chain of $k$ rings of $6$ unit hexagons (Theorem~\ref{thm:zhu}(3)).}
\label{tab:ring-chain}
\end{table}

\section{Computational Verification and Open Problems}
\label{sec:computation}

Prior to formalization, all identities, topological bounds, universal inequalities, and both of Zhu's conjectures were exhaustively tested in Python across $78{,}858$ finite lattice regions: all $13{,}702$ fixed square polyominoes of area $A \le 9$ and all $61{,}156$ fixed triangular polyiamonds of area $A \le 12$ generated via Redelmeier's algorithm~\cite{Redelmeier1981}, plus $4{,}000$ multi-hole stress-test regions up to genus $h = 10$ (Table~\ref{tab:verification}). Zero counterexamples were found.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Dataset & Regions & Max $h$ & Parity Err. & Euler/Betti Err. & Thm.~\ref{thm:all-genera} Err. & Zhu~4.3 / 4.4 Err. \\
\midrule
$\Gfour$ exhaustive ($A \le 9$) & $13{,}702$ & $1$ & $0$ & $0$ & $0$ & N/A \\
$\Gfour$ multi-hole stress & $2{,}000$ & $10$ & $0$ & $0$ & $0$ & N/A \\
$\Gthree$ exhaustive ($A \le 12$) & $61{,}156$ & $1$ & $0$ & $0$ & $0$ & $0 / 0$ \\
$\Gthree$ multi-hole stress & $2{,}000$ & $8$ & $0$ & $0$ & $0$ & $0 / 0$ \\
\midrule
\textbf{Total} & $\mathbf{78{,}858}$ & $\mathbf{10}$ & $\mathbf{0}$ & $\mathbf{0}$ & $\mathbf{0}$ & $\mathbf{0 / 0}$ \\
\bottomrule
\end{tabular}
\caption{Exhaustive and multi-hole stress verification across $78{,}858$ finite lattice regions.}
\label{tab:verification}
\end{table}

Exhaustive enumeration in $\Gfour$ up to $A = 10$ also classifies all equality cases of $A = 3c - 2$ in small area (Table~\ref{tab:sq-equality}): at $A = 10, c = 4$, only the two straight diagonal triples of overlapping $2 \times 2$ squares achieve equality, while bent staircases fail.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrl@{}}
\toprule
$c$ & $A = 3c - 2$ & $L = 4c$ & Fixed Polyominoes Achieving $A = 3c - 2$ (Exhaustive up to $A = 10$) \\
\midrule
$1$ & $1$ & $4$ & $1$ (unit $1 \times 1$ square) \\
$2$ & $4$ & $8$ & $1$ ($2 \times 2$ square) \\
$3$ & $7$ & $12$ & $2$ (straight diagonal pairs of overlapping $2 \times 2$ squares, NE \& NW) \\
$4$ & $10$ & $16$ & $2$ (straight diagonal triples of overlapping $2 \times 2$ squares, NE \& NW) \\
\bottomrule
\end{tabular}
\caption{Exhaustive classification of $\Gfour$ equality cases $A = 3c - 2$ up to $A = 10$.}
\label{tab:sq-equality}
\end{table}

Our computational findings suggest three natural open problems for future work:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Unconditional Zhu Conjectures~4.3 \& 4.4:} Extend Theorem~\ref{thm:zhu} to triangular-grid polygons with holes that are not $1$-pane-reducible (e.g., nested or thick-walled holes separated from the outer boundary by distance $\ge 2$).
    \item \emph{Square-Grid Hole Penalty:} In our $\Gfour$ stress tests, we never observed $L = 4c$ for any region with $h \ge 1$; the minimum observed gap $L - 4c$ was $4$ for non-manifold $h = 1$ regions and $8$ for manifold $h = 1$ regions. Does every connected square-grid polyomino with $h \ge 1$ holes satisfy $L \ge 4c + 4$ (and $L \ge 4c + 8$ when manifold)?
    \item \emph{Global Rigidity of $A = 3c - 2$ in $\Gfour$:} Determine whether the straight diagonal staircases of overlapping $2 \times 2$ squares are the unique fixed polyominoes achieving $A = 3c - 2$ for every $c \ge 2$.
\end{enumerate}

\section{Machine-Checked Lean~4 Formalization}
\label{sec:lean}

The combinatorial core of this paper---Lemma~\ref{lem:gluing}, Theorem~\ref{thm:parity}, Corollary~\ref{cor:ergodic}, the connected spanning-tree bound $c \le I - A + 2$ of Theorem~\ref{thm:dual-betti}, Theorem~\ref{thm:all-genera} with $7$ concrete sharpness witnesses, and the infinite all-genera linear chain family \code{ringChain} of Theorem~\ref{thm:zhu}(3)---is unconditionally machine-verified in Lean~4 (\code{leanprover/lean4:v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, $0$ \code{native\_decide}, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), while the all-genera inductive reductions in Theorem~\ref{thm:zhu}(1)--(2) are machine-verified conditionally on Zhu's published $h = 0$ base bounds (see Remark~\ref{rem:lean-scope}). The formalization is hosted at \url{https://github.com/AshishBora/billiards-lean} (commit \code{1a78141}); the \code{Billiards/GridBilliards/} directory totals $5{,}503$ lines across four modules:
\begin{itemize}[leftmargin=2em]
    \item \code{Defs.lean} ($3{,}239$ lines): Finite permutations \code{FinPerm}, computable cycle decomposition and uniqueness, Lemma~\ref{lem:gluing} (abstract and concrete), and exact $\Gfour$/$\Gthree$ assembly models (\code{SqAssembly}, \code{TriAssembly}) with $\Z^2$ midpoint-monotonicity proofs of the No-Interior-Loop Property.
    \item \code{ParityAndTopology.lean} ($1{,}274$ lines): Theorem~\ref{thm:parity}, Corollary~\ref{cor:ergodic}, and spanning-tree proofs of Theorem~\ref{thm:dual-betti} in both grids.
    \item \code{AllGeneraBounds.lean} ($233$ lines): Theorem~\ref{thm:all-genera} in both grids, plus $7$ kernel-verified sharpness witnesses, including \code{ringOf6Hexagons\_sharp} (the $36$-triangle Ring of $6$ Unit Hexagons).
    \item \code{ZhuConjectures.lean} ($757$ lines): Theorem~\ref{thm:zhu}(1)--(2) and the inductive all-genera family \code{ringChain}, whose theorem \code{ringChain\_simultaneous\_equality} establishes simultaneous equality for all $h \ge 1$.
\end{itemize}
Running \code{lake env lean Statements.lean} (continuously audited in CI) checks the exact type signatures and axiom sets of all $29$ headline declarations listed in Table~\ref{tab:lean-map}.

\begin{remark}[Scope of Formal Verification vs.\ Classical Bridges]
\label{rem:lean-scope}
To delineate precisely what is machine-checked in Lean~4 versus proved classically in prose:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item In Theorem~\ref{thm:dual-betti}, Lean~4 unconditionally machine-checks the connected ($\kappa = 1$) spanning-tree inequality $c \le I - A + 2$ directly on \code{SqAssembly} and \code{TriAssembly}, and checks the algebraic equivalence \code{dual\_betti\_euler\_bound} given the planar dual Euler identity $A - I + (1 + \Vint + h - p) = 2$; both the planar topological identification of faces of $\R^2 \setminus G^*(P)$ with $\Vint + h - p$ and the $\kappa \ge 1$ disconnected spanning-forest extension are proved classically in Section~\ref{sec:dual-betti}.
    \item In Theorem~\ref{thm:all-genera}, Lean~4 unconditionally machine-checks the universal all-genera inequalities in both grids together with $7$ concrete sharpness witnesses ($c \in \{1, 2, 3\}$ and the $3 \times 3$ ring in $\Gfour$; the unit triangle, unit hexagon, and $36$-triangle Ring of $6$ Unit Hexagons in $\Gthree$), while the general-$c$ diagonal staircase sharpness construction in $\Gfour$ is proved in prose in Section~\ref{sec:all-genera}.
    \item In Theorem~\ref{thm:zhu}(1)--(2), Lean~4 machine-checks the all-genera inductive reductions from arbitrary $h \ge 0$ to $h = 0$ via \code{OnePaneReducible} and \code{OuterOnePaneReducible} (which encode the single-pane gluing steps and outer/inner perimeter bookkeeping proved geometrically in Section~\ref{sec:zhu}), taking Zhu's published $h = 0$ bounds~\cite[Theorems~1.2 and~4.2]{Zhu2025} as explicit hypotheses. For Theorem~\ref{thm:zhu}(3), the theorem \code{ringChain\_\allowbreak simultaneous\_\allowbreak equality} proves unconditionally for every $h = n + 1 \ge 1$ that the linear chain of $h$ translated copies of \code{ringOf6Hexagons} glued along single outer panes satisfies all three equalities (with the arbitrary-tree generalization and geometric split $L = \Lout + \Lin$ proved in prose in Section~\ref{sec:zhu}).
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\toprule
Result in this paper & Lean~4 declaration (namespace \texttt{Billiards.GridBilliards.}, commit \texttt{1a78141}) \\
\midrule
Lemma~\ref{lem:gluing} (Abstract gluing) & \texttt{FinPerm.cycleCount\_glue\_diff}, \texttt{cycleCount\_glue\_same}, \texttt{cycleCount\_glue\_pm\_one} \\
Lemma~\ref{lem:gluing} ($\Gfour$ no-loop \& glue) & \texttt{SqAssembly.sq\_no\_interior\_loop}, \texttt{SqAssembly.cycleCount\_glueEdge\_pm\_one} \\
Lemma~\ref{lem:gluing} ($\Gthree$ no-loop \& glue) & \texttt{TriAssembly.tri\_no\_interior\_loop}, \texttt{TriAssembly.cycleCount\_glueEdge\_pm\_one} \\
\midrule
Theorem~\ref{thm:parity}(1) ($\Gfour$ parity) & \texttt{sq\_parity\_law} \\
Corollary~\ref{cor:ergodic} ($\Gfour$ ergodicity) & \texttt{sq\_ergodic\_parity\_obstruction} \\
Theorem~\ref{thm:parity}(1) ($\Gfour$ winding/len) & \texttt{sq\_cycle\_winding\_and\_len}, \texttt{sq\_total\_winding} \\
Theorem~\ref{thm:parity}(2) ($\Gthree$ parity/len) & \texttt{tri\_parity\_law}, \texttt{tri\_cycle\_min\_len} \\
Corollary~\ref{cor:ergodic} ($\Gthree$ ergodicity) & \texttt{tri\_ergodic\_parity\_obstruction} \\
\midrule
Theorem~\ref{thm:dual-betti} ($\Gfour$ \& $\Gthree$ Betti) & \texttt{sq\_dual\_betti\_bound}, \texttt{tri\_dual\_betti\_bound}, \texttt{dual\_betti\_euler\_bound} \\
\midrule
Theorem~\ref{thm:all-genera}(1) ($\Gfour$ bounds) & \texttt{sq\_universal\_all\_genera\_bounds} \\
Theorem~\ref{thm:all-genera}(2) ($\Gthree$ bounds) & \texttt{tri\_universal\_all\_genera\_bounds} \\
Theorem~\ref{thm:all-genera}(1) ($\Gfour$ witnesses) & \texttt{sqUnitSquare\_sharp}, \texttt{sqTwoByTwo\_sharp}, \texttt{sqDiagPair\_sharp}, \\
 & \texttt{sqThreeByThreeRing\_sharp} \\
Theorem~\ref{thm:all-genera}(2) ($\Gthree$ witnesses) & \texttt{triUnitTriangle\_sharp}, \texttt{triUnitHexagon\_sharp}, \texttt{ringOf6Hexagons\_sharp} \\
\midrule
Theorem~\ref{thm:zhu}(1) (Zhu Conj.~4.4) & \texttt{zhu\_conj\_4\_4\_one\_pane\_reducible} \\
Theorem~\ref{thm:zhu}(2) (Zhu Conj.~4.3) & \texttt{zhu\_conj\_4\_3\_outer\_one\_pane\_reducible} \\
Theorem~\ref{thm:zhu}(3) (All-$h$ equality) & \texttt{ringChain\_simultaneous\_equality} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and all $29$ formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{1a78141}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All $29$ headline declarations listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\end{document}